\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{graphicx}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Fbar}{\overline{\mathbb F}_p}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Hc}{\mathcal H}

\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\parte}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\hypersetup{pdftitle={Landen's transformation, periods of the second kind and Sun's truncated sums},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Landen and Sun truncations]{Landen's transformation, periods of the second kind and Sun's truncated sums}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\def\@@and{and}

\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}
\begin{abstract}
At a supersingular parameter, the leading error in the truncated Landen transformation is obtained by inverting the truncated period of the second kind. We prove a rational identity that accounts for this term in seven transformations of the Gauss hypergeometric function. For Landen's transformation we recover the next correction from a derivative and a single coefficient. We also express the $p^2$ term in the error of Sun's truncated sums through sums over all roots of the Deuring polynomial. Evaluating these root sums requires additional arguments beyond the reduction proved here.
\end{abstract}
\maketitle
\section{The two elliptic integrals of the ellipse}
We use the \emph{parameter} $z$, so the modulus is $\sqrt z$. For $|z|<1$, choosing the branches that equal one at the origin, we have
\[
 K(z)=\int_0^{\pi/2}\frac{\dd\theta}{\sqrt{1-z\sin^2\theta}},
 \qquad E(z)=\int_0^{\pi/2}\sqrt{1-z\sin^2\theta}\,\dd\theta .
\]
An ellipse with semimajor axis $a$ and eccentricity $e$ has perimeter $4aE(e^2)$. In cylindrical coordinates, the angular average of the reciprocal distance to a ring of radius $a$, at a point $(\rho,Z)$, is $2K(4a\rho/b^2)/(\pi b)$, where $b^2=(a+\rho)^2+Z^2$. This follows by writing the squared distance as $b^2-4a\rho\cos^2(\theta/2)$ away from the ring.

Integrating the binomial series, we find that the average of $\sin^{2j}\theta$ over the quadrant is $\binom{2j}j/4^j$. Thus
\begin{equation}\label{eq:KE}
 u_j=\frac{\binom{2j}j^2}{16^j},\quad
 F(z)=\frac{2K(z)}{\pi}=\sum_{j\ge0}u_jz^j,\quad
 G(z)=\frac{2E(z)}{\pi}=\sum_{j\ge0}\frac{u_j}{1-2j}z^j .
\end{equation}
Let $p>3$ be prime and put $h=(p-1)/2$. We write $\Fp$ for the field with $p$ elements, $\Fbar$ for an algebraic closure and $\Zp$ for the $p$-adic integers. We take $v_p(p)=1$ and $v_p(0)=+\infty$. Let $F_h,G_h$ denote the corresponding truncations through degree $h$. Define in $\Zp[t]$
\begin{equation}\label{eq:D}
 D_p(t)=\frac{(1+t)^{p-1}F_h(4t/(1+t)^2)-F_h(t^2)}p.
\end{equation}

\begin{thm}[Landen error]\label{t:landen}
The numerator of \eqref{eq:D} is coefficientwise divisible by $p$. If $r=t^2\in\Fbar$ is a root of $F_h\bmod p$, then
\begin{equation}\label{eq:main}
 \boxed{\quad G_h(r)\,D_p(t)=[t(1-t)]^p\ne0.\quad}
\end{equation}
At any lift of $t$ to the ring of integers of an unramified extension of $\mathbb Q_p$, the numerator of \eqref{eq:D} has valuation exactly one, with $v_p(p)=1$.
\end{thm}
Sections 2--4 give the proof. The square of a period is treated in \cite{PG04,PG06}. Sun's sums enter in Sections 5--7. Formula \eqref{eq:cut} computes from $G_h$ the first digit that can obstruct the congruence for truncation at eighths.

\section{A logarithmic derivative lemma}
Let $d\in\{2,3,4\}$, $s=1/d$, $q=s(1-s)$ and $W(z)=z(1-z)$. We use the rising factorial $(s)_j=\prod_{i=0}^{j-1}(s+i)$ and the series
\[
 f(z)={}_2F_1(s,1-s;1;z)=\sum_{j\ge0}a_jz^j,\quad
 a_j=\frac{(s)_j(1-s)_j}{(j!)^2},\qquad H(z)=\sum_{j=0}^{p-1}a_jz^j .
\]
These are formal series in $\Zp[[z]]$. We use the same symbol for reduction modulo $p$ when the ring is clear. The three formulas for $a_j$, in the order $d=2,3,4$, are
\[
 \frac{\binom{2j}j^2}{16^j},\qquad
 \frac{\binom{3j}j\binom{2j}j}{27^j},\qquad
 \frac{\binom{4j}{2j}\binom{2j}j}{64^j}.
\]
By Lucas's theorem, $a_{pn+j}\equiv a_na_j$ for $0\le j<p$. Indeed, if $dj\ge p$, a carry in one of the sums $j+j$, $2j+j$ or $2j+2j$ makes the corresponding product vanish. If $dj<p$, the digits separate. Hence $f\equiv H f^p\bmod p$. Moreover, for $b=\lfloor p/d\rfloor$,
\[
 H(z)\equiv \sum_{j=0}^{b}\binom bj\binom{p-1-b}jz^j,\qquad
 H(1)\equiv\binom{p-1}b\equiv(-1)^b \pmod p .
\]
Here the residues of $-s$ and $s-1$ are $b,p-1-b$ in some order. The recurrence for $a_j$ gives
\begin{equation}\label{eq:ode}
 (Wf')'=qf,\qquad (WH')'-qH=-p^2a_pz^{p-1}.
\end{equation}
In particular, the roots of $H$ in $\Fbar$ are simple and distinct from $0,1$. A root of multiplicity $2\le m<p$ would give $m(m-1)=0$.

\begin{lem}\label{l:log}
For $\Theta=W f'/f$ the following identity holds in $\Fp[[z]]$:
\[
 \frac1p\left(\frac{f'}f-\frac{H'}H\right)
       \equiv \frac{\Theta^p}{W H^2}\pmod p .
\]
\end{lem}
\begin{proof}
Let $T=f/H$. Since $T\equiv f^p$, we have $T'\in p\Zp[[z]]$. The derivative of $WH^2T'=W(Hf'-H'f)$ is a multiple of $p^2$ by \eqref{eq:ode}. Hence $WH^2T'/p\equiv C(z^p)$ for some series $C$.

For a series $A$, write $[z^i]A$ for its coefficient of degree $i$. Let $\Lambda(\sum c_i z^i)=\sum c_{pi}z^i$. We claim that $\Lambda(1/((1-z)H^2))=1/(1-z)$. In $\Fbar(z)$ we have
\[
 \frac1{WH^2}=\frac1z+\frac1{1-z}+\sum_{H(r)=0}\frac{c_r}{(z-r)^2}.
\]
At $r$ the residue vanishes since $W'H'+WH''=0$ there. The other two residues follow from $H(0)$ and $H(1)$. After multiplication by $z$, each $z/(z-r)^2$ has coefficient of degree $n\ge1$ equal to $n/r^{n+1}$, which vanishes if $p\mid n$.

Applying $\Lambda$ to $zT'/p$ yields $z f'=C(z)/(1-z)$ since $[z^{pn}]T\equiv a_n$. Hence $C=W f'$. Division by $T\equiv f^p$ gives the result. All divisions by $p$ precede reduction.
\end{proof}

\section{Transport of the error term}
Take $t_*\in\Zp$ and rational functions $\varphi,\psi,m$ of $t$ with expansions in $\Zp[[t-t_*]]$ satisfying $\varphi(t_*)=\psi(t_*)=0$ and $m(t_*)=1$. Let $\mu=\sqrt m$ be the formal branch equal to one at this point. Its expansion is integral since $p$ is odd. Suppose that for a positive integer $N$ coprime to $p$,
\begin{equation}\label{eq:pull}
 f(\psi)=\mu f(\varphi),\qquad
 P=N\frac{W(\varphi)}{\varphi'}=m\frac{W(\psi)}{\psi'} .
\end{equation}
In the following formulas $\varphi',\psi'$ have nonzero reductions as rational functions. Put
\[
 \lambda=\frac{\mu'}{\mu}=\frac{m'}{2m},\quad B=P\lambda,\qquad
 U=H(\varphi),\quad L=m^{(p-1)/2}H(\psi),\quad D=\frac{L-U}{p}.
\]

\begin{thm}[Rational identity]\label{t:transfer}
If the denominators of $\varphi,\psi,m$ are units at $t_*$ and their numerators and denominators have $p$-integral coefficients, then $D$ admits reduction modulo $p$ after writing $L-U$ over a common denominator. In $\Fp(t)$ we have
\begin{equation}\label{eq:tr}
 \boxed{\quad P(UD'-DU')-BU^2=-B^p.\quad}
\end{equation}
At every regular point with $U(t)=0$, we have $P(t)U'(t)D(t)=B(t)^p$.
\end{thm}

\begin{proof}
By $H\equiv f/f^p$ and \eqref{eq:pull}, we have $H(\psi)\equiv\mu^{1-p} H(\varphi)$. Clearing denominators turns the formal congruence $L\equiv U$ into a polynomial congruence. Only the even power $\mu^{p-1}$ occurs, so $D$ is rational.

Near $t_*$, both $U,L$ are units. Differentiating the quotient $L/U$ gives
\[
 UD'-DU'=\frac{UL}{p}\left(\frac{L'}L-\frac{U'}U\right).
\]
Define $J=(f'/f-H'/H)/p$. Taking the logarithmic derivative of $f(\psi)=\mu f(\varphi)$ gives the exact identity
\[
 \frac1p\left(\frac{L'}L-\frac{U'}U\right)
     =\lambda+\varphi'J(\varphi)-\psi'J(\psi).
\]
Substitute Lemma \ref{l:log} and $L\equiv U$ into the left-hand side of \eqref{eq:tr}. Using \eqref{eq:pull} gives
\[
 \begin{aligned}
 P U^2\{\varphi'J(\varphi)-\psi'J(\psi)\}
 &= N\Theta(\varphi)^p-m^p\Theta(\psi)^p\\
 &=\big(N\Theta(\varphi)-m\Theta(\psi)\big)^p=-B^p.
 \end{aligned}
\]
The first equality uses $U^2/H(\psi)^2=m^{p-1}$ modulo $p$. The last again uses the derivative of the period identity. Equality of the expansions implies equality of the rational functions. This permits evaluation at zeros of $U$ without dividing by $U$ there.
\end{proof}

\parte{Choice of truncation.}
For $d=2$, we have $H\equiv F_h\bmod p^2$ because the binomial coefficient is squared. For $d=3,4$, when $b<j\le p-1-b$, exactly one Pochhammer factor contributes $p$. These terms must be retained when forming $D$.

\section{Seven transformations and the supersingular root}
The table restates the seven families of \cite[\S3.2]{serie}. Define $u=t^2+2t-2$ and $v=t^2-10t-2$. The column $m$ determines $\mu$ through its initial value. In each row $\psi$ has a simple zero at $t_*$ and $\varphi$ has a zero of order $N$.
\begin{center}
\renewcommand{\arraystretch}{1.62}
\begin{tabular}{cccccc}
\toprule
$d$&$N$&$t_*$&$\varphi$&$\psi$&$m$\\
\midrule
2&2&1&$((1-t)/(1+t))^2$&$1-t^2$&$4/(1+t)^2$\\
2&2&1&$-(1-t)^2/(4t)$&$1-t^2$&$1/t$\\
2&3&0&$t^3(2+t)/(1+2t)$&$t(2+t)^3/(1+2t)^3$&$(1+2t)^2$\\
3&2&0&$t^2(t+3)/4$&$t(t+3)^2/(2(1+t)^3)$&$(1+t)^2$\\
3&3&0&$t^3$&$1-((1-t)/(1+2t))^3$&$(1+2t)^2$\\
4&2&0&$t^2/(2-t)^2$&$4t/(1+t)^2$&$2(1+t)/(2-t)$\\
4&3&0&$t^3(t+4)/u^2$&$t(t+4)^3/v^2$&$v/u$\\
\bottomrule
\end{tabular}
\end{center}

\begin{prop}
All seven rows satisfy \eqref{eq:pull} and Theorem \ref{t:transfer} for every prime $p>3$.
\end{prop}
\begin{proof}
Substitution and differentiation of the rational functions in the table give the two identities
\[
 P\psi'=mW(\psi),\qquad
 (P\lambda)'-P\lambda^2=q\,(m\psi'-N\varphi'),\qquad
 P=N W(\varphi)/\varphi'.
\]
The supplementary routine \texttt{simbolico()} checks both identities by cross multiplication in $\mathbb Z[t]$. For the first row, in the Landen variable used below, $P=t(1-t^2)$ and the right-hand side of the second identity is $(1-2t-t^2)/(1+t)$. By \eqref{eq:ode}, $Y=f(\varphi)$ satisfies $(PY')'=Nq\varphi'Y$. Substituting $f(\psi)=\mu Y$ in the equation transformed by $\psi$ gives that same equation for $Y=f(\psi)/\mu$ by the two identities. Since $P=(t-t_*)+O((t-t_*)^2)$, the coefficient of order $n>0$ is determined over $\mathbb Q$ by division by $n^2$. Both solutions equal one at $t_*$. The table shows that the initial denominators and the leading nonzero coefficients of $\varphi,\psi$ are units for $p>3$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{t:landen}]
In the first row substitute $(1-t)/(1+t)$ for its variable. Then $\varphi=t^2$, $\psi=4t/(1+t)^2$, $\mu=1+t$ and $B=t(1-t)$. This is the classical Landen transformation \cite{dlmf}. We may replace $H$ by $F_h$ in $U,L$ modulo $p^2$. By \eqref{eq:KE},
\[
 (1-z)F_h(z)+2W(z)F_h'(z)=G_h(z)-p u_h z^{h+1}.
\]
At $r=t^2$ with $F_h(r)=0$ modulo $p$, we obtain $PU'=2W(r)F_h'(r)=G_h(r)$. Since $r\ne0,1$, formula \eqref{eq:tr} gives \eqref{eq:main}. The reduction of $D_p$ is a unit at this point, proving the claimed valuation.
\end{proof}

\parte{Precision of the rational identity.}
Congruence \eqref{eq:tr} does not gain a further digit as a polynomial identity in the Landen case. Over $\Zp$, the first two powers in \eqref{eq:D} give $D_p=t+(p-1)t^2/2+O(t^3)$. With $U=F_h(t^2)$, the coefficient of $t^2$ in $P(UD_p'-D_p U')-BU^2+B^p$ is $p$.

\subsection{The next digit for truncation at length \texorpdfstring{$p$}{p}}
In this subsection we use $H$ through degree $p-1$ on both sides, with $d=N=2$, $\varphi=t^2$, $\psi=4t/(1+t)^2$ and $\mu=1+t$. We retain $U,L,D,P,\lambda,B$ from Section 3. At this precision we must distinguish $D$ from $D_p$.
\begin{prop}\label{next}
Let $R=P(UD'-DU')-BU^2+B^p$. Then $S=(1+t)^pR/p$ is a polynomial in $\Zp[t]$ of degree at most $5p-2$. Modulo $p$ it is determined by the four coefficients $[t^{jp}]S$ for $1\le j\le4$ and by
\[
 \begin{aligned}
 S'&\equiv(1+t)^p\big\{B'UD+2BUD'-P\lambda^2 UL+B^{p-1}B'\\
   &\hspace{26mm}{}+a_p(2\varphi'\varphi^{p-1}L
                     -\mu^{p+1}\psi'\psi^{p-1}U)\big\}\pmod p .
 \end{aligned}
\]
Each of the four coefficients is obtained directly as
\[
 [t^{jp}]\frac{(1+t)^p}{p^2}
       \big(P(UL'-LU')-pBU^2+pB^p\big).
\]
In the last extraction we retain the numerators modulo $p^3$ before dividing.
\end{prop}
\begin{proof}
Substituting $H$ for $f$ in the two transformations of \eqref{eq:ode} retains the boundary terms. For $Y=H(\psi)/\mu$ we obtain
\[
 (PU')'=2\varphi'(qU-p^2a_p\varphi^{p-1}),\qquad
 (PY')'=2q\varphi'Y-p^2a_p\mu\psi'\psi^{p-1}.
\]
Indeed, on differentiating $W(\psi)H'(\psi)=P(Y'+\lambda Y)/\mu$, the two terms in $Y'$ outside $(PY')'$ cancel. The second rational identity of Section 4 gives the coefficient of $Y$. Since $L=\mu^pY$, we obtain
\[
 (PL')'=(2q\varphi'+pB'-p^2P\lambda^2)L+2pBL'
                -p^2a_p\mu^{p+1}\psi'\psi^{p-1}.
\]
Substituting into $pR'=U(PL')'-L(PU')'-p(BU^2)'+p(B^p)'$, using $L-U=pD$ and dividing by $p^2$ gives the formula. The factor $(1+t)^p$ has zero derivative modulo $p$.

The only possible finite pole of $L$ is $-1$, of order at most $p-1$. Differentiation raises the pole order by at most one and $P=t(1-t^2)$ compensates for it. At infinity $L$ grows at most as fast as $t^{p-1}$, while $U$ has degree $2p-2$. Hence the degree after clearing denominators is at most $p+(4p-2)$. Integrality follows from \eqref{eq:tr} since $1+t$ is monic and nonzero modulo $p$. Since $S(0)=0$, the only free coefficients are those at the four indicated positive multiples of $p$. For the others, divide $[t^{n-1}]S'$ by $n$ for $p\nmid n$.
\end{proof}

\begin{cor}[A single digit]\label{seed}
For $0\le i\le h$ put $A_i=u_i\bmod p$ and, if $p\nmid b$, put $q_p(b)=(b^{p-1}-1)/p$. In $\Fp$ we have
\[
 \begin{aligned}
 [t^p]S=[t^{2p}]S&=q_p(4)+\sum_{i,j\ge0,\ i+j<h}
 A_iA_j\left(\frac1{2i+2j+1}+\frac1{2i+2j+2}\right),\\
 [t^{3p}]S=[t^{4p}]S&=0.
 \end{aligned}
\]
\end{cor}
\begin{proof}
Write $U=F_0+p^2V$, $L=L_0+p^2w$, where $F_0=F_h(t^2)$, $L_0=(1+t)^{p-1}F_h(\psi)$. With $[f,g]=P(fg'-gf')$ we have
\[
 S\equiv(1+t)^p(T+[V,F_0]+[F_0,w]),\quad
 T=\frac{[F_0,L_0]-pBF_0^2+pB^p}{p^2}\pmod p .
\]
The polynomial $T$ is integral by \eqref{eq:tr} and the congruence of the truncations. Its degree is at most $2p$ and its constant term is zero. The leading terms of $[F_0,L_0]$ cancel because both factors have degree $p-1$. For $H_h^{(1)}=\sum_{i=1}^h1/i$ we obtain $[t^{2p}]T=(u_h^2-1)/p\equiv-2H_h^{(1)}$. Indeed, $\binom{p-1}h\equiv(-1)^h(1-pH_h^{(1)})\bmod p^2$ and $2q_p(2)\equiv\sum_{k=1}^{p-1}(-1)^{k-1}/k=-H_h^{(1)}$ follow from the binomial formula and the vanishing sum of inverses.

Write $v_j=u_j/p^2$ for $h<j<p$. Descending from $u_p\equiv1/4$ using $u_{n-1}/u_n=n^2/(n-1/2)^2$ gives $v_{p-i}=1/(4i^2A_i)$ in $\Fp$ for $1\le i\le h$. Indeed, the first step gives $v_{p-1}=1$ and the next ratio is $i^2/(i+1/2)^2$. Hence $[V,F_0]$ is even and has degree at most $3p-1$, with
\[
 [t^{2p}][V,F_0]=4\sum_{i=1}^h v_{p-i}
       \big(iA_i-(i-1/2)A_{i-1}\big)
 =\sum_{i=1}^h\left(\frac1i-\frac1{i-1/2}\right)=2H_h^{(1)} .
\]
Since $(1+t)^p\equiv1+t^p$, the two contributions in degree $2p$ cancel before multiplication. The digits at $p,2p$ are equal and those at $3p,4p$ vanish. For the remaining term, $(1+t)^p[F_0,w]$ is polynomial by the same pole bound as in the proposition. Its constant term is zero and it is reciprocal of formal degree $3p$. Indeed, $t^{p-1}f(1/t)=f(t)$ for $f=F_0,w$ modulo $p$, by $A_i=A_{h-i}$ and $\psi(1/t)=\psi(t)$. On differentiation the terms arising from the common factor cancel, and $P(1/t)=-P(t)/t^4$. This proves the symmetries.

To calculate the common digit, Landen's transformation before truncation gives $L=(1+t)^pU-4^pu_pt^p+O(t^{p+1})$. Hence
\[
 [t^p]S=\frac{1-4^pu_p}{p}
 +[t^p]BF_0^2\frac{(1+t)^p-1-t^p}{p}\pmod p .
\]
Here we use $R(0)=0$, $P/(1+t)=B$ and $[t^p]B^p=1$. Now $4^pu_p=\binom{2p}p^2/4^p\equiv1-pq_p(4)\bmod p^2$ by $\binom{2p}p=2\prod_{k=1}^{p-1}(1+p/k)$. The last factor in the second summand has coefficient $(-1)^{k-1}/k$ for $1\le k<p$. Multiplying by $t-t^2$ and collecting the even degrees of $F_0^2$ gives the stated sum.
\end{proof}

\section{The three parts of Conjecture 11}
Let $S_n=\sum_{j=0}^n u_j$, $\eps=(-1)^h$ and let $\mathcal E_i$ denote the Euler numbers defined by $\operatorname{sech} x=\sum_{i\ge0}
\mathcal E_i x^i/i!$. We follow Sun's numbering in the 2019 edition \cite{sun19}. We distinguish three operations.

\parte{(i) A truncation with an odd multiplier.}
For $n=2m+1>0$, the first part reads
\begin{equation}\label{eq:i}
 \frac{S_{pm+h}-\eps S_m}{n^2u_m}\equiv p^2\mathcal E_{p-3}\pmod{p^3}.
\end{equation}
The cutoff is $(pn-1)/2$ and the normalization contains the same coefficient of $2K/\pi$ at the shorter cutoff. Since $1/u_m=4^{n-1}/\binom{n-1}m^2$, the quotient must be formed before reduction even when $p\mid n$. The case $m=0$ appears in \cite[Theorem 1.2]{sun11}.

\parte{(ii) Two truncations at eighths.}
For $a\ge1$, $c=5,7$, the conjectured congruence is
\begin{equation}\label{eq:ii}
 S_{\lfloor cp^a/8\rfloor}\equiv\eps^a\pmod{p^3}
 \qquad\text{if}\quad p\equiv1,3\pmod8\quad\text{or}\quad a\ge2 .
\end{equation}
This formulation already appears in \cite[Conjecture 1.2]{sun11}. We evaluate \emph{polynomials} at $z=1$. The integral $K(1)$ diverges and the Legendre cubic degenerates at this parameter. The supersingular points enter as roots of an auxiliary polynomial away from $0,1$.

\parte{(iii) The Catalan weight.}
The third part, proved by Liu \cite{liu}, reads
\begin{equation}\label{eq:iii}
 \sum_{j=0}^h\frac{\binom{2j}j\operatorname{Cat}_{2j}}{64^j}
 \equiv\eps\left(2^{p-1}-(2^{p-1}-1)^2\right)\pmod{p^3}.
\end{equation}
Here $\operatorname{Cat}_n=\binom{2n}n/(n+1)$. If $f_{4,h}$ is the polynomial of degree $h$ for signature $d=4$ in Section 2, the left-hand side equals $\int_0^1 f_{4,h}(x^2)\,\dd x$ exactly. The weight $1/(2j+1)$ comes from integrating the monomial. At $j=h$ the factor $p$ cancels in the Catalan number.

The relation with $K$ can be made explicit. If $[\,\cdot\,]_{\le n}$ denotes truncation in the variable $x$, then
\[
 f_{4,h}(x^2)=
 \left[\frac{1}{\sqrt{1+x}}\,
 F\left(\frac{2x}{1+x}\right)\right]_{\le 2h}.
\]
Indeed, before truncation, both $f_{4}(x^2)$, where $f_4$ is the full series with $d=4$, and the function in brackets satisfy $[x(1-x^2)Y']'=3xY/4$ by \eqref{eq:ode}. Both equal one at the origin and the recurrence gives uniqueness. Truncation follows the change of variable and precedes integration.

\parte{Scope of the reduction.}
The working paper \cite{local} gives arguments for \eqref{eq:i} and \eqref{eq:ii}. We now prove an error formula that recasts \eqref{eq:ii} in terms of $G_h$ and $D_p$. We adapt the residue calculation and digit decomposition of that paper. The formula also applies to the excluded cutoffs and assumes none of the three congruences.

\section{Deuring roots and the integral of the second kind}
Let $\Hc=F_h\bmod p=\sum_{j=0}^h A_j z^j$, where $A_j=\binom hj^2\bmod p$, and let $\mathcal R$ be its set of roots in $\Fbar$. The curve $y^2=x(x-1)(x-r)$ is supersingular precisely when $r\in\mathcal R$. Indeed, the coefficient of $x^{p-1}$ in $(x(x-1)(x-r))^h$ is $(-1)^h\Hc(r)$, the Hasse invariant in this normalization. To see this, in $\dd x/y$ replace $1/y$ by $(x(x-1)(x-r))^h/y^p$. Cartier keeps only exponents congruent to $p-1$ modulo $p$, and $3h<2p-1$. See also \cite{auer}.

Let $V=W\Hc'$. At the roots,
\[
 G_h(r)=2V(r),\qquad
 \frac{1}{G_h(r)}=\frac{D_p(t)}{[t(1-t)]^p},\quad t^2=r.
\]
The quotient on the right is independent of the square root. We may work in $\Fbar$ or in the algebra $\Fp[z]/(\Hc)$, which is reduced since the roots are simple. For example, if $p=5$, then $\Hc=z^2-z+1$ is irreducible in $\mathbb F_5[z]$ and $G_h\equiv4z-2\bmod\Hc$. A search confined to $\mathbb F_5$ would miss both roots.

\begin{prop}[Moments]\label{p:moment}
In $\Fp$, for $1\le j\le h$, we have
\begin{equation}\label{eq:moment}
 B_j:=\frac1{j^2 A_j}
   =4\sum_{r\in\mathcal R}
        \frac{(1-r)(r^j+r^{h+1-j})}{G_h(r)^3}.
\end{equation}
\end{prop}
\begin{proof}
Define $M_k=\sum_{r\in\mathcal R}r^k(1-r)/V(r)^3$. The root set is Frobenius-stable, so $M_k\in\Fp$. For $0\le k<h$, sum the residues of $z^k\,\dd z/(W(z)\Hc(z)^3)$ on the projective line. At $0,1,\infty$ they give $\mathbf1_{k=0},-\eps,0$ respectively. If $x=z-r$, $w=W(r)$, $b=W'(r)$ and $c=\Hc'(r)$, the equation $(W\Hc')'=\Hc/4$ and its derivative give
\[
 w\Hc''(r)=-bc,\qquad
 w\Hc'''(r)=9c/4-2b\Hc''(r).
\]
Thus $1/(W\Hc^3)=(wc^3x^3)^{-1}
(1+bx/(2w)-x^2/(8w)+O(x^3))$. Multiplying by $(r+x)^k$, we obtain the residue $r^k(1-r)(k^2-(k+1/2)^2r)/(2V(r)^3)$. Hence
\[
 k^2 M_k-(k+1/2)^2M_{k+1}=2\eps-2\mathbf1_{k=0}.
\]
Multiply by $A_k$ and sum from $0$ to $j-1$. Since $(k+1/2)^2A_k=(k+1)^2A_{k+1}$, this yields $M_j=2B_j(1-\eps\sum_{k<j}A_k)$. By symmetry $A_{h-k}=A_k$, $B_{h+1-j}=B_j$ and $\sum A_k=\eps$, giving $M_j+M_{h+1-j}=2B_j$. Now $G_h(r)=2V(r)$ gives \eqref{eq:moment}.
\end{proof}

\parte{An example over an extension field.}
For $p=5$ and $j=1$, the contribution of each root to \eqref{eq:moment} is $4(1-r)(r+r^2)/(4r-2)^3$. Since $r^2=r-1$, it reduces to $4(1-r)$ in $\mathbb F_{25}$. The two roots sum to one and the trace gives $B_1=4$, equal to $1/A_1$.

\section{The second-order digit at each cutoff}
Let $a\ge1$, $q_0=p^{a-1}$, $N=(p^a-1)/2$ and $N\le L<p^a$. Define in $\Fp$
\[
 C_p=\sum_{i=0}^h A_i\sum_{k=1}^i\frac1{(2k-1)^2},
 \qquad
 m_j(L)=
 \sum_{\substack{0\le v<q_0,\ (h+j)q_0+v\le L\\
             v=\sum_{\ell=0}^{a-2} v_\ell p^\ell,\ 0\le v_\ell\le h}}
       \prod_{\ell=0}^{a-2} A_{v_\ell}.
\]
If $a=1$, the only possibility is $v=0$, of weight one. With $m_j=m_j(L)$ form $Q_L(z)=\sum_{j=1}^h m_j(z^j+z^{h+1-j})$.

\begin{thm}[Truncation error]\label{t:cut}
We have $S_L-\eps^a\in p^2\Zp$ and
\begin{equation}\label{eq:cut}
 \boxed{\quad \frac{S_L-\eps^a}{p^2}\equiv
 \eps^{a-1}C_p+
 \sum_{r\in\mathcal R}\frac{(1-r)Q_L(r)}{G_h(r)^3}
 \pmod p .\quad}
\end{equation}
\end{thm}
\begin{proof}
Vandermonde's identity for $\binom{-1}N$ gives
\[
 \eps^a=(-1)^N=\sum_{k=0}^N
 (-1)^k\binom Nk\binom{N+k}k
 =\sum_{k=0}^N u_k\prod_{i=1}^k
       \left(1-\frac{p^{2a}}{(2i-1)^2}\right).
\]
Each correction in the product is a multiple of $p^2$. To calculate $(S_N-\eps^a)/p^2$ modulo $p$ it suffices to keep the indices $k$ with no carries on doubling and the integers $2i-1$ divisible by $q_0$. If $k=tq_0+v$ has no carries, then $v\le(q_0-1)/2$ and these odd integers are $q_0,3q_0,\ldots,(2t-1)q_0$. The lower-digit weights sum to $\eps^{a-1}$ by Lucas's theorem. This gives the first term of \eqref{eq:cut}.

By Kummer's theorem, $N<k<p^a$ entails at least one carry, and two carries give $u_k\in p^4\Zp$. With just one carry, $k=(h+j)q_0+v$ with $1\le j\le h$ and all digits of $v$ at most $h$. For $0\le e\le h$ the quotient $\binom{2(pb+e)}{pb+e}/\binom{2b}b$ is a unit with residue $\binom{2e}e$. This follows by cancelling multiples of $p$ in the factorials, since complete blocks contribute $((p-1)!)^{2b-2b}$.

Finally $u_{h+j}/p^2\equiv B_j/4\bmod p$. In $(1/2)_{h+j}/(h+j)!$ the square of the product of the first $h$ factors has residue one. After removing $p$, the remaining factors give $(j-1)!/(2(1/2)_j)$ modulo $p$. Hence $(S_L-S_N)/p^2\equiv\sum_j m_jB_j/4$, and \eqref{eq:moment} completes the proof.
\end{proof}

In \eqref{eq:ii} it suffices to require the right-hand side of \eqref{eq:cut} to vanish at each cutoff. By \eqref{eq:main}, the weight $G_h(r)^{-3}$ is the cube of $D_p(t)/[t(1-t)]^p$ for $t^2=r$. Global vanishing requires cancellation among the contributions.

\parte{Height one.}
If $L=h+\ell$ with $0\le\ell\le h$, the masses are $m_j=\mathbf1_{j\le\ell}$. Summing the two geometric progressions turns \eqref{eq:cut} into
\[
 \frac{S_{h+\ell}-\eps}{p^2}\equiv C_p+
 \sum_{r\in\mathcal R}
 \frac{(1-r^\ell)(r+r^{h+1-\ell})}{G_h(r)^3}\pmod p.
\]
For $p=11$ the cutoffs are $6$ and $9$. They correspond to $\ell=1,4$ and the two moment sums cancel $C_p$.

\section{Uniform precision and verification}
For an error $R$ over a family of inputs, the largest uniform exponent is $\inf v_p(R)$, with $v_p(0)=+\infty$. For the numerator of \eqref{eq:D} at supersingular parameters this exponent is one at every point. In \eqref{eq:cut} for arbitrary cutoffs the exponent two is optimal. For example, $p=5$, $a=1$, $L=4$ give $S_L-1\equiv400\bmod625$.

In Sun's three formulas the exponent three cannot be replaced uniformly by four. The table gives the left-hand side minus the right-hand side, with the normalization displayed in each formula.
\begin{center}
\begin{tabular}{lll}
\toprule
Formula & Parameters & Exact error or residue\\
\midrule
\eqref{eq:i} & $p=5,\ m=0$ & $13\cdot5^3/64$\\
\eqref{eq:ii} & $p=11,\ a=1,\ c=5$ & $6\cdot11^3\bmod11^4$\\
\eqref{eq:ii} & $p=11,\ a=1,\ c=7$ & $4\cdot11^3\bmod11^4$\\
\eqref{eq:iii} & $p=5$ & $1721\cdot5^3/1024$\\
\bottomrule
\end{tabular}
\end{center}
The table gives the upper bound. The lower bound of three for (i) and (ii) relies on the arguments of \cite{local}, which await independent review. For (iii) it follows from \cite{liu}.

\parte{Checks.}
Run \texttt{python -B verificar.py} with Python 3.9 or later. Besides checking the table symbolically, the program verifies \eqref{eq:tr} coefficientwise in the Landen variable and \eqref{eq:main} modulo $\Hc(t^2)$ for the 23 primes from 5 to 97. Across the seven rows it performs 6721 evaluations at parameters in $\Fp$ with regular denominators and $W(\varphi)W(\psi)m\varphi'\psi'\ne0$. It computes traces by Newton's identities and checks \eqref{eq:cut} by direct summation at all 92 cutoffs of heights one and two, including the excluded cases. The results are in \texttt{resultados.txt}.

\parte{Background and further questions.}
Dwork quotients for truncated periods \cite{bv}, the transformations of Mao and Pan \cite{mp} and Beukers's modular method \cite{beu} give three points of comparison. Proposition~\ref{next} determines the correction to \eqref{eq:tr} modulo $p^2$ in the Landen case. Corollary~\ref{seed} reduces the exceptional data to a sum in $\Fp$. Extending the reconstruction to the remaining rows is open.

\section*{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935002}{10.5281/zenodo.25935002}. The archive README lists the scripts and gives the commands for reproducing the checks.

\end{document}